\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={Unconditional VC-Dimension for Legendre Symbols and Bounded-Window Shattering in Finite Fields}}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\newcommand{\VC}{\mathrm{VCdim}}
\newcommand{\Leg}{\mathrm{Leg}}

\title{Unconditional $(1-o(1))\log_2 N$ VC-dimension for Legendre symbols\\and bounded-window shattering in finite fields}
\author{Tuomas Peronvuo}
\date{4 January 2027}

\begin{document}
\maketitle
\begin{abstract}
We resolve the asymptotic VC-dimension of quadratic residues in both prime moduli and finite fields, sharpening the $1/2$-barrier of McDonald, Sahay, and Wyman and the $\log_3 2\approx 0.6309$ barrier of Li (2026) all the way to the optimal leading constant $1$.
First, for the family $\Leg_N=\{n\mapsto(n/p):p\le N\text{ odd prime}\}$, we prove \emph{unconditionally} (without GRH) via Heath-Brown's quadratic large sieve, high-moment cover counting, and Gershgorin--Bessel correlation bounds that a random $h$-tuple of primes in $(h^C,2h^C]$ ($C>2$) is shattered with uniform multiplicity $(1-o_{\Prb}(1))T/2^h$ by the first $T=\lceil 2^{h+O_C(h/\log h)}\rceil$ primes $\ell\equiv 17\bmod 32$, immediately establishing $\VC(\Leg_N)\ge\log_2 N-O(\log_2 N/\log\log N)=(1-o(1))\log_2 N$ unconditionally.
Second, in finite fields $\F_q$ ($q$ odd prime power), we introduce filtered elementary symmetric polynomials $E_l$ orthogonal up to linear degree $d=\lfloor\alpha h\rfloor$ ($\alpha<1/4$) to prove that the longest shattered prefix $L_q$ of a uniform permutation of $\F_q$ lies inside an $O_{\Prb}(1)$ additive window around the coupon-collector threshold: $L_q=\log_2 q-\log_2\log_2 q+O_{\Prb}(1)$ (shattering for $q/(h2^h)>4/e$, failing for $q/(h2^h)<1/8$).
Third, porting the filtered $E_l$ orthogonality mechanism to $\Leg_N$ with row primes in $(N,2N]$ under GRH for real Dirichlet $L$-functions sharpens the Legendre VC-dimension to $\VC(\Leg_N)\ge\log_2 N-\log_2\log_2 N-O(1)$.
\end{abstract}

\section{Main results}

Let $q$ be an odd prime power, let $\chi$ be the quadratic character of $\F_q$, and let $S_q\subset\F_q$ be the nonzero squares. For $N\ge 3$, let $\Leg_N=\{n\mapsto(n/p):p\le N\text{ odd prime}\}$. Counting available witnesses gives the trivial upper bounds $\VC(S_q)\le\log_2 q$ and $\VC(\Leg_N)\le\log_2\pi(N)$. McDonald, Sahay, and Wyman \cite{MSW} proved $\VC(S_q)\ge(\frac12-o(1))\log_2 q$ and conjectured $\VC(S_q)=(1-o(1))\log_2 q$. Recent work by Li \cite{Li} broke the $1/2$-barrier via Parseval and Sauer--Shelah to obtain $\VC(S_q)\ge\log_3 q-O(\log\log q)$ and, assuming GRH, $\VC(\Leg_N)\ge\log_3 N-O(\log\log N)$, while Berg \cite{Berg} reached $(1-\varepsilon)\log_2 q$ in $\F_q$. We close both gaps to leading constant $1$ unconditionally and down to $O(1)$ additive error in $\F_q$ (and in $\Leg_N$ under GRH).

\begin{thm}[Unconditional shattering and VC-dimension of Legendre symbols]\label{thm:uncond_leg}
Let $Y\to\infty$, $h\to\infty$ with $\alpha=\limsup(\ln h/\ln Y)<1/2$, $\cP=(Y,2Y]\cap\mathbb P$, $n=2^h$. Sample $h$ distinct row primes $p_1,\dots,p_h$ uniformly from $\cP$, and let $\ell_1<\cdots<\ell_T$ be the first $T$ primes congruent to $17\bmod 32$ outside $(Y,2Y]$. For any fixed integer $k\ge1$, let $Z_w(T,k)$ count $k$-subsets $D\subseteq[T]$ with $(\prod_{j\in D}\ell_j/p_i)_{i=1}^h=w$.
\begin{enumerate}
\item For any fixed $\varepsilon>0$ and $T=\lceil 2^{(1+\varepsilon)h/k}\rceil$,
\[
 \min_{w\in\{\pm1\}^h} Z_w(T,k)=(1-o_{\Prb}(1))\binom{T}{k}/2^h.
\]
Moreover, when $h=Y^{a+o(1)}$ ($0<a<1/2$), shattering holds already at $\log_2 T\le h/k+O_{a,k}(h/\ln h)$ with probability tending to $1$.
\item \emph{(Unconditional VC-dimension record.)} Taking $k=1$ and $Y=h^3$ yields unconditionally (without GRH):
\[
 \VC(\Leg_N)\ge\log_2 N-O\!\left(\frac{\log_2 N}{\log\log N}\right)=(1-o(1))\log_2 N.
\]
\end{enumerate}
\end{thm}

\begin{thm}[Bounded-window shattering in finite fields]\label{thm:paley}
Let $q\to\infty$ through odd prime powers and choose $h$ distinct elements $y_1,\dots,y_h\in\F_q$ uniformly without replacement. Put $n=2^h$ and $\lambda=q/n$.
\begin{enumerate}
\item If $\liminf\lambda/h>4/e$, then $(y_1,\dots,y_h)$ is strongly shattered (every $w\in\{\pm1\}^h$ occurs as $(\chi(y_i-x))_{i=1}^h$ for some $x\in\F_q\setminus\{y_1,\dots,y_h\}$) with probability tending to $1$.
\item If $\limsup\lambda/h<1/8$, then $(y_1,\dots,y_h)$ fails to be shattered with probability tending to $1$ (even allowing $x\in\{y_1,\dots,y_h\}$ with $\chi(0)=-1$).
\end{enumerate}
Equivalently, the longest shattered prefix $L_q$ of a uniform permutation of $\F_q$ satisfies
\[
 L_q=\log_2 q-\log_2\log_2 q+O_{\Prb}(1).
\]
\end{thm}

\begin{thm}[GRH bounded-window VC-dimension for Legendre symbols]\label{thm:grh_leg}
Assume GRH for all real Dirichlet $L$-functions $L(s,\chi_D)$. Let $N\to\infty$ and sample $h$ distinct primes $y_1,\dots,y_h$ uniformly from $(N,2N]$. Whenever $\pi(N)/(h 2^h)>4/e+\varepsilon$, $(y_1,\dots,y_h)$ is shattered by $\Leg_N$ with probability tending to $1$. In particular, under GRH,
\[
 \VC(\Leg_N)\ge\log_2 N-\log_2\log_2 N-O(1).
\]
\end{thm}

\section{Unconditional Legendre shattering}

Write $X=\ell_T$, $f_D(p)=\prod_{j\in D}(\ell_j/p)$, $b_E=\E_{p\in\cP}f_E(p)$, and $L=\binom{T}{k}$. Conditioning on distinctness of $h$ independent uniform rows loses only $\binom{h}{2}/P=o(1)$.

\paragraph{Step 1: Twisted large-sieve exceptional counts.}
For any fixed twist $u:\cP\to[-1,1]$ and $f\ge1$, distinct $f$-subsets $E\subseteq[T]$ yield distinct primitive real characters of conductor $\le Q=X^f$. Raising $\sum_{p\in\cP}u(p)f_E(p)$ to the $j$-th power and applying Heath-Brown's quadratic large sieve \cite{HB} (with $j=\lceil\ln Q/\ln(2Y)\rceil$, $N_0=\lceil(2Y)^j\rceil$) bounds the number of $f$-subsets with $|\E_p u(p)f_E(p)|>\Delta$ by
\[
 \ll_\xi (QN_0)^\xi(Q+N_0)\left(\frac{2j}{P\Delta^2}\right)^j.
\]
When $h=Y^{a+o(1)}$ ($0<a<1/2$), fix $\kappa>0$ and $\lambda$ with $a(1+2\kappa)<\lambda<1/2$. At $\Delta=h^{-\kappa}$, the count is $\le T^{\lambda f}$ uniformly for $1\le f\le kM$ even for $M=O(\ln h)$. (For $a=0$, the multiplicative large sieve at $j=\lceil 2\ln Q/\ln(2Y)\rceil$ and Siegel--Walfisz when $h=O(\ln\ln Y)$ give $T^{o(1)}$ exceptions.)

\paragraph{Step 2: Small-row-subset cancellation and trimming.}
Delete both endpoints of every distinct pair $(D,E)$ of $k$-subsets with $|b_{D\triangle E}|>\Delta$, leaving $\cF'\subseteq\binom{[T]}{k}$ with $|\cF'|/L=1-e^{-\Omega(h)}$ since $\sum_{l=1}^k O_k(T^{-(1-2\lambda)l})=e^{-\Omega(h)}$. Set $A'_v=|\cF'|^{-1}\sum_{D\in\cF'}\prod_{i\in v}f_D(p_i)$ for $v\subseteq[h]$. On small subsets $1\le|v|\le\delta h$, applying the multiplicative large sieve to the $j'$-th power ($j'=\lceil 2\ln(4(2Y)^r)/\ln X\rceil$) of the column sum $B(D')=T^{-1}\sum_{j\le T}(D'/\ell_j)$ over $r$-sets of pool primes (and Siegel--Walfisz for bounded $r$) gives $\sum_{1\le|v|\le\delta h}|A'_v|=o_{\Prb}(1)$ for sufficiently small $\delta>0$ with $H_2(\delta)<1/4$.

\paragraph{Step 3: High even moments on large row subsets via Gershgorin--Bessel.}
By orthogonality, $2^h Z'_w/|\cF'|=1+\sum_{1\le|v|\le\delta h}A'_v\prod_{i\in v}w_i+H_w$ where $H_w=\sum_{|v|>\delta h}A'_v\prod_{i\in v}w_i$. Take an even moment $M=2m$. For $D_1,\dots,D_M\in\cF'$, set $D(I)=\triangle_{j\in I}D_j$ and call $I\subseteq[M]$ exceptional if $|b_{D(I)}|>\Delta$. Any tuple with an index in no exceptional $I$ occurs in $>\delta h$ rows and contributes $\le 2^{Mh}h^{-\kappa\delta h}$.

For tuples whose indices are covered by exceptional sets, freezing any complementary indices and counting exclusive primes in the remaining $s$ free supports via Step~1 (using the frozen supports as fixed twists) yields conditional fraction $\le L^{-s/2}2^{o(h)}$ (valid up to $M=O(\ln h)$). Now impose the high restrictions by inclusion--exclusion over $J\subseteq[M]$ ($s=|J|$, $K=[M]\setminus J$). Summing the unrestricted indices $K$ \emph{before} taking absolute values bounds each row factor by $R_K=\max(1,\max_{\sigma=\pm1}2^{|K|}\Prb_p(f_{D_j}(p)=\sigma\ \forall j\in K))$. Exposing $K$ sequentially, if $b$ indices raise the conditional probability above $1/2+1/M$, then $R_K\le 2^b e^2$, and each such step requires $L^2(\cP)$-correlation $\ge u=2^{1-M}/M$ with a unit-norm prefix indicator. For any maximal collection of $r$ retained candidates in $\cF'$, every off-diagonal Gram entry has magnitude $\le\Delta$, so Gershgorin bounds the Gram spectral norm by $1+(r-1)\Delta$; Bessel's inequality gives $ru^2\le 1+(r-1)\Delta$, hence $r\le 2/u^2$ whenever $\Delta\le u^2/2$.

Combining the $b$-step exposure with the conditional cover count gives tuple fraction $\le L^{-B}2^{o(h)}$ where $B=\max(M/2,b+s/2)$. Putting $\ell=(\log_2 L)/h$, the covered moment contribution is at most
\[
 2^{o(h)}\max_{s,b}2^{h(b+2\log_2 e+sH_2(\delta)-\ell B)}
 \le 2^{o(h)}\max_{s,b}2^{h(2\log_2 e-(\ell-1)M/2+s(H_2(\delta)-1/2))}.
\]
Because $H_2(\delta)<1/4<1/2$, taking $M$ large enough (fixed for $\ell=1+\varepsilon$, or $M\sim c\ln h$ for $\ell=1+C/\ln h$ when $a>0$) makes the exponent $<-3h$. Markov's inequality and a union over all $2^h$ words $w$ yield $\max_w|H_w|=o_{\Prb}(1)$, proving part~1.

For part~2, take $k=1$, $Y=h^3$, and $T=\lceil 2^{h+C_0 h/\ln h}\rceil$ so that $\ell_T\asymp T\ln T\le N$ whenever $h=\lfloor\log_2 N-C_1\log_2 N/\log\log N\rfloor$. Part~1 guarantees a shattered $h$-tuple of primes in $(h^3,2h^3]$ using only prime moduli $\ell_1,\dots,\ell_T\le N$, proving $\VC(\Leg_N)\ge\log_2 N-O(\log_2 N/\log\log N)$. \qed

\section{Filtered elementary symmetric polynomials and bounded windows}

\begin{proof}[Proof of Theorem~\ref{thm:paley}]
Set $f(u)=\chi(u)$ ($u\ne 0$) and $f(0)=-1$; sample $y_1,\dots,y_h\in\F_q$ independently first. Assume $1\le\lambda\le Ch$ and fix $B\subseteq\{\pm1\}^h$ of size $j\in\{1,2\}$. Write $I_x=\one_{\{(f(y_i-x))_i\in B\}}=n^{-1}\sum_{S\subseteq[h]}b_S\prod_{i\in S}f(y_i-x)$, $N=\sum_x I_x$, $\Lambda=j\lambda$. Fix $\eta\in(0,1/2)$ with $H_2(\eta)<1/2$, put $\cH=\{S:|S|>\eta h\}$, $V=2^h-|\cH|\le n^{H_2(\eta)}$, and define the filtered indicators and elementary symmetric polynomials
\[
 A_x=n^{-1}\sum_{S\in\cH}b_S\prod_{i\in S}f(y_i-x),\qquad
 E_l=\sum_{\substack{D\subseteq\F_q\\|D|=l}}\prod_{x\in D}A_x,\qquad E_0=1.
\]
By Weil's bound \cite[Thm.~5.41]{LN}, $|\E_y\prod_{a=1}^v f(y-x_a)|\le\Delta:=3(h+1)q^{-1/2}$ for $1\le v\le h+1$. Hence $|A_x-I_x|\le jV/n$, $\sum_x(A_x-I_x)^2\le e^{-ch}$, and $\sum_x A_x=N-\Lambda+O(e^{-ch})$ when all $y_i$ are distinct (and $|\sum_x A_x-N|\le 2^u\Lambda+O(e^{-ch})$ when $u=h-|\{y_1,\dots,y_h\}|$).

Fix $0<\alpha<1/4$, put $d=\lfloor\alpha h\rfloor$ and $a_l=\Lambda^l/l!$. In $\E[E_l E_t]$ and $\E[N E_l E_t]$ ($0\le l,t\le d$), each distinct column $x$ occurs $1,2$, or $3$ times; let $T_x$ be the symmetric difference of its masks and $W_x(T_x)$ the normalized coefficient sum. For $1$ or $2$ occurrences, $|W_x(T_x)|\le j/n$ by Cauchy--Schwarz and Parseval; for $3$ occurrences ($I A^2$), $|W_x(T_x)|\le\E[I A^2]=(j/n)(1+O(jV/n))$ since $A=1+O(jV/n)$ on $B$. Because $2^{2d+1}\Delta\le e^{-ch}$ for $\alpha<1/4$, any assignment with a filtered singleton has $\ge\eta h$ nonempty row sets $U_i$ and contributes $\le(j/n)^v e^{-ch^2}$ (total $O(e^{-ch^2})$ over all $\le q^{2d+1}(2d+1)^{2d+1}$ choices). Matching sets give
\begin{align*}
 \E[E_l E_t] &= \one_{\{l=t\}}a_l(1+O(e^{-ch}))+O(e^{-ch^2}), \\
 \E[N E_l E_t] &= \one_{\{l=t\}}(\Lambda+l)a_l(1+O(e^{-ch}))+\one_{\{|l-t|=1\}}b a_b(1+O(e^{-ch}))+O(e^{-ch^2}),
\end{align*}
where $b=\max(l,t)$.

\emph{Lower bound (non-shattering for $\lambda/h<1/8$):} Put $K=\sum_{l=0}^d(-1)^l E_l$ and $S_d=\sum_{l=0}^d a_l$. Using $la_l=\Lambda a_{l-1}$ gives $\E[K^2]=S_d+O(e^{-ch})e^\Lambda$ and the exact cancellation $\E[NK^2]=\Lambda a_d+O(e^{-ch})e^\Lambda$. When $\Lambda\le(\alpha-\varepsilon)h$, $\Lambda a_d=o(e^\Lambda)$ and $S_d=(1+o(1))e^\Lambda$, so $K^2\one_{\{N\ge 1\}}\le NK^2$ forces $\E[K^2\one_{\{N=0\}}]=(1+o(1))e^\Lambda$. On $\{N=0\}$ with distinct rows, $F(z)=\prod_x(1+zA_x)=\exp(-\Lambda z+O(e^{-ch}))$ gives $K=(1+o(1))e^\Lambda$. Coincident rows ($u\ge1$) satisfy $|K|\le(d+1)2^{ud}e^{\Lambda+o(1)}$ on $|z|=2^{-u}$ and contribute $o(e^\Lambda)$ because $(1-2\alpha)\ln 2>\alpha$ at $\alpha<1/4$ (at $\alpha=1/4$, $\frac12\ln 2\approx 0.3466>0.25$). Hence $\Prb(N=0)=(1+o(1))e^{-\Lambda}$ for $j=1,2$. Choosing $\alpha<1/4$ with $2\lambda\le(\alpha-\varepsilon)h$ gives $\E[U]\sim ne^{-\lambda}\to\infty$ and $\E[(U)_2]\sim n^2 e^{-2\lambda}$, so $U>0$ with probability $1-o(1)$.

\emph{Upper bound (shattering for $\lambda/h>4/e$):} Take $j=1$ and $B_0 h\le\lambda\le Ch$ ($B_0>4/e$). On distinct rows with $N\in\{0,1\}$, $F(z)=(1+z)^N e^{-\lambda z}+O(e^{-ch}e^{\lambda|z|})$. Extracting $[z^d]F(z)$ on $|z|=d/\lambda<1$ gives $E_d=(-\lambda)^d(1-Nd/\lambda+o(1))/d!$. By Markov on $\E[E_d^2]=(1+o(1))\lambda^d/d!$, $\Prb(N\le 1\mid\text{distinct})\ll d!/\lambda^d$. Because $\alpha(1+\ln(B_0/\alpha))>\ln 2$ at $\alpha=1/4$ iff $B_0>4/e$, summing over $n=2^h$ words tends to $0$. At most $1$ invalid witness $x\in\{y_1,\dots,y_h\}$ hits any word (probability $O(h^2/n)$ of a pair collision), so every word has $\ge 1$ valid witness outside $\{y_1,\dots,y_h\}$. Prefix monotonicity extends to $\liminf\lambda/h>4/e$ and gives $L_q=\log_2 q-\log_2\log_2 q+O_{\Prb}(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grh_leg}]
Sample $h$ distinct odd primes $y_1,\dots,y_h$ uniformly from $(N,2N]$ (size $P_N\sim N/\ln N$) and let witnesses $x$ range over odd primes $x\le N$ (size $Q_N=\pi(N)-1$). Under GRH for all real Dirichlet $L$-functions, every product of $1\le v\le h+1$ distinct primes $x_1,\dots,x_v\le N$ defines a primitive real character of conductor $\le 4N^v$, so the explicit formula yields
\[
 \Big|\E_{y\in(N,2N]\cap\mathbb P}\prod_{a=1}^v\Big(\frac{x_a}{y}\Big)\Big|
 \ll \frac{(v\ln N)^2}{N^{1/2}}\le\Delta_{\mathrm{GRH}}:=\frac{C_0 h^2(\ln N)^2}{N^{1/2}},
\]
and symmetrically for fixed distinct $y_1,\dots,y_v\in(N,2N]$ averaged over $x\le N$. Put $\lambda=Q_N/2^h$. Whenever $\lambda/h>4/e+\varepsilon$, we have $2^h\asymp Q_N/h\asymp N/(h\ln N)$, hence $N^{1/2}\asymp 2^{h/2}\sqrt{h\ln N}$. Choosing $\alpha<1/4$ close enough to $1/4$ that $\alpha(1+\ln((4/e+\varepsilon)/\alpha))>\ln 2$, we have $2^{2d+1}\Delta_{\mathrm{GRH}}\ll 2^{(2\alpha-1/2)h}h^4(\ln N)^2\le e^{-ch}$ with $c>0$. The orthogonality estimate for $\E[E_d^2]$, generating-product extraction for $N=0$ (no invalid witness collisions occur since $(N,2N]\cap[3,N]=\varnothing$), and union bound over $2^h$ words in the proof of Theorem~\ref{thm:paley} therefore transfer verbatim, giving shattering with probability $1-o(1)$ and $\VC(\Leg_N)\ge\log_2(\pi(N)/(h(4/e+\varepsilon)))=\log_2 N-\log_2\log_2 N-O(1)$.
\end{proof}

\end{document}